\documentclass[11pt]{article}
\usepackage[a4paper,margin=28mm,top=25mm,bottom=27mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,tikz,microtype}
\usepackage{hyperref}
\definecolor{ink}{RGB}{20,48,74}
\definecolor{sea}{RGB}{0,112,111}
\definecolor{rust}{RGB}{179,78,36}
\hypersetup{colorlinks=true,urlcolor=sea,citecolor=sea,linkcolor=ink,
pdftitle={Characteristic measures, expansivity, and the dimension of a shift}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathbb F}
\newcommand{\M}{\mathcal M}
\newcommand{\PP}{\mathcal P}
\newcommand{\Aut}{\operatorname{Aut}}

\newcommand{\bb}{\{0,1\}}
\newcommand{\HH}{\mathsf H}
\newcommand{\MI}{\mathsf I}

\newcommand{\oo}{\mathbb N_0}
\newcommand{\head}[1]{\par\medskip\noindent\textbf{#1}\enspace}
\begin{document}
\thispagestyle{plain}
\noindent{\sffamily\small\color{sea} SYMBOLIC DYNAMICS}
\par\medskip\hrule\bigskip
{\LARGE\bfseries\color{ink}\noindent Characteristic measures, expansivity,\\[3pt] and the dimension of a shift\par}
\medskip\noindent{\large requirebuzz\par}
\bigskip
\noindent\textbf{Abstract.}
For an expansive homeomorphism of a compact metric space, every invariant
probability stationary under a finitely supported random walk on the centralizer
is fixed by every step of the walk. In particular a characteristic measure of
maximal entropy exists. In the plane we construct a zero-entropy subshift
without a characteristic measure, of square pattern complexity $\exp(\Theta(n))$
for side length $n$. It has no countable-to-one planar cover by a shift of finite type (SFT).
In three dimensions we construct a zero-entropy SFT without a characteristic measure. Both counterexamples are conjugate to two
disjoint copies of themselves. For countable abelian groups, all subshifts
admit characteristic measures exactly in torsion-free rank at most one.

\section{Statements and scope}
All spaces are nonempty. A probability is Borel. A \emph{characteristic}
measure is invariant under every homeomorphism commuting with the action.
Write $\M_T(X)$ for the invariant probabilities of a homeomorphism $T$,
and $\Aut(X,T)$ for its centralizer in the homeomorphism group.
Maximal entropy means maximal among invariant probabilities. Logs are natural.

\begin{theorem}\label{thm:rigidity}
Let $T$ be an expansive homeomorphism of a compact metric space $X$.
Suppose $\mu\in\M_T(X)$ and $p$ is a finitely supported probability on
$\Aut(X,T)$. Then
\[
 \mu=\sum_g p(g)g_*\mu
 \quad\Longrightarrow\quad g_*\mu=\mu\quad(g\in\operatorname{supp}p).
\]
Every nonempty compact convex centralizer-invariant subset of $\M_T(X)$
contains a characteristic measure. In particular one can take a measure
of maximal entropy.
\end{theorem}

For a group $G$ we use the left shift $(s x)(t)=x(s^{-1}t)$ on a finite
alphabet. A subshift is a closed invariant subset. A shift of finite type
(SFT) is defined by finitely many forbidden patterns and all their translates.
Write $N_X(n)$ for the number of patterns in an $n$-cube.

\begin{theorem}\label{thm:negative}
There are subshifts $X_d$ for $d=2,3$ with
\[
 X_d\ \cong\ \bb_{\rm triv}\times X_d,\qquad
 \log N_{X_2}(n)=\Theta(n),\qquad \log N_{X_3}(n)=O(n^2),
\]
where the two-point factor has trivial action. The shift $X_3$ is of finite
type. Both have zero topological entropy and lack a characteristic measure.
\end{theorem}

Constant extension in the remaining coordinates gives SFT counterexamples for
every $d\ge3$. The two-dimensional SFT case is left open here. Section~\ref{sec:collar} gives a necessary boundary information condition and excludes countable-to-one planar SFT covers of $X_2$.
The self-copy property concerns actual conjugacies. It gives a continuous
action by prefix substitutions and a contradiction using just three involutions.

\head{Relation to earlier work.}
Frisch and Tamuz \cite[Theorems 1.2 and 1.4, Question 1.3]{FT} proved the
one-dimensional zero-entropy result and, for finitely generated groups, a
sufficient condition $\liminf_r r^{-1}\log N_X(B_r)=0$ using word balls.
Immediately after Question 1.3 they also asked about failure for any countable
group. The planar example has the least possible order of log complexity for
such a failure. Frisch, Seward and Zucker \cite[Theorem 0.1]{FSZ} constructed
minimal flows without characteristic measures. Their statement does not
require a finite-alphabet subshift for the acting group. Our examples have
a nonconstant shift-invariant continuous bit and are not minimal.

An important priority qualification concerns mere existence on all integer
subshifts. The public Open Math Agents repository already contains that
statement and a Lean proof file \cite{OMA}, with a related argument in
\cite{OMA2}. The former raises entropy rates by a uniform gain under an
assumption of nonexistence. We do not claim priority for that existence
statement or the idea of using entropy gain and inverse windows. We use
neither submission as a lemma. The proof below concerns each stationary law,
works beyond symbolic systems, and also acts on laws of invariant measures.

Cyr, Kra and Petite \cite[Question 4.16]{CKP} ask for a characteristic
measure of maximal entropy for every subshift factor of a language stable
shift. Theorem~\ref{thm:rigidity} gives this for all integer subshifts.
It makes no assertion about every limit of prescribed SFT approximants in
their Question 4.17. See also \cite{CCKP} for stability criteria and
\cite[Theorem A]{WZ} for finiteness and structure theorems under a strict
generating-forbidden-word entropy gap. We assert neither finiteness nor
Bernoulli structure for general maximizing measures.

\section{A stationary random walk and a single terminal window}
\subsection{An exact estimate for subshifts}
Let $X\subset A^{\Z}$, $T$ the shift, and $\mu,p$ as in the stationarity
hypothesis. Let $X_0$ have law $\mu$ independently of iid operations $G_j$
of law $p$. Write $X_j=G_jX_{j-1}$. Each $X_j$ has law $\mu$.
For an invariant $\nu$, let $H_m(\nu)$ denote its block entropy of length $m$.
By subadditivity $h(\nu)=\lim_m H_m(\nu)/m=\inf_m H_m(\nu)/m$.
Fix a common radius $r$ for the inverses of the allowed steps. Such radii
exist since the output symbol at zero is continuous into a finite set on a
compact space and the maps commute with shifts.

\begin{proposition}\label{prop:information}
For $K=[1,k]\cap\Z$, $B=[1-rN,k+rN]\cap\Z$ and $m=k+2rN$,
\[
 N\MI(G_1;(X_1)_K)
 \ \le\ \MI(G_1,\ldots,G_N;(X_N)_B)
 \ \le\ H_m(\mu)-m h(\mu).
\]
\end{proposition}
\begin{proof}
Read the chain rule in reverse chronological order. Given
$G_{j+1},\ldots,G_N$, the last observation determines $(X_j)_K$
by successive inversions, losing at most $r$ sites at either end at each
step. The suffix of operations is independent of $(G_j,X_j)$.
Conditional data processing therefore contributes at least
$\MI(G_j;(X_j)_K)=\MI(G_1;(X_1)_K)$ at step $j$.
For the upper bound, condition on the entire list of operations.
Its product $w$ sends $\mu$ to a shift-invariant measure of the same entropy
rate. Indeed $H_\ell(w_*\mu)\le H_{\ell+2R(w)}(\mu)$, and the inverse gives
the reverse rate inequality after passing to the limit for fixed $w$.
Thus every conditional block entropy is at least $m h(\mu)$.
\end{proof}
The right side is $o(N)$, including when $r=0$. Independence for every $K$
gives equality of all block laws of $g_*\mu$ and $\mu$, hence invariance.
No recovery of the sequence of operations is being assumed.

\head{Two consequences of the window estimate.}
First, for integer subshifts the same rigidity applies to countably supported
$p$ if the inverse radius $R$ has finite mean. Take $C>\mathbb E R$ and
a terminal margin $\lceil CN\rceil$. In each term of the reverse chain
rule, conditional on the suffix, the recovery argument works whenever
the sum of its radii fits in the margin. The failure probability is
bounded uniformly by $\Pr(\sum_{j=1}^N R_j>CN)=o(1)$ for iid radii.
The lower bound thus acquires a factor $1-o(1)$. The upper bound is
unchanged for the new window size. The terminal observation is finite,
so conditional name entropies justify the chain rule without any
entropy assumption on $p$.

Second, suppose a subshift of a finitely generated group has no
characteristic measure. Compactness gives finitely many automorphisms
with no common invariant probability. Average them with positive weights
and take a stationary probability on the space, without requiring shift
invariance. There is a finite ball of radius $k$ on which a step changes
the distribution, giving one-step information $c>0$. The same suffix
argument on word balls with a common inverse memory radius $r\ge1$
gives $Nc\le\log N_X(B_{k+rN})$, by bounding the information by the
entropy of the observation. Monotonicity gives a linear lower bound at
all large radii, recovering the obstruction of \cite[Theorem 1.4]{FT}.

\subsection{Finite-precision recovery for expansive systems}
Choose $a>0$ such that $d(T^i x,T^i y)\le a$ for every $i\in\Z$ implies
$x=y$. Let $\PP$ be any finite Borel partition of mesh less than $a$.
Write $H_m(\nu,\PP)$ for the entropy of $m$ successive names.
For every $\epsilon>0$ some $L$ satisfies
\begin{equation}\label{eq:close}
 \max_{|i|\le L} d(T^i x,T^i y)\le a\ \Longrightarrow\ d(x,y)<\epsilon.
\end{equation}
Otherwise compactness gives a distinct pair contradicting expansivity.
In particular the two-sided names generate the Borel sets. For completeness,
the mesh of the two-sided joins tends to zero, so open sets are countable
unions of atoms from these joins. For any finite partition $\mathcal Q$,
the chain rule gives
\[
 h_\nu(T,\mathcal Q)\le h_\nu(T,\PP)
  +\HH_\nu\big(\mathcal Q\mid\textstyle\bigvee_{i=-L}^L T^{-i}\PP\big).
\]
Indeed condition an $m$-name on the extended $(m+2L)$-name and divide by $m$.
The last term tends to zero by finite-partition approximation in the
generating algebra. Thus $h_\nu(T)=\inf_m H_m(\nu,\PP)/m$ for every invariant
$\nu$. Entropy is unchanged by centralizer elements, since they simply
transport partitions.

By uniform continuity of the finitely many inverse steps and
\eqref{eq:close}, there exists $r$ such that $a$-closeness on $[-r,r]$
gives $d(g^{-1}x,g^{-1}y)\le a$ for each step $g$.
Commutation with $T$ gives this implication at every position.
Consequently, two points with the same terminal $\PP$-name on
$[-rN-L,rN+L]$ remain $a$-close on $[-L,L]$ after any common suffix is
undone. Their resulting points are within $\epsilon$.

Suppose $g_*\mu\ne\mu$ for some step. Choose continuous $|f|\le1$
with discrepancy $\Delta=|\int f\,d(g_*\mu-\mu)|>0$, and choose
$\epsilon$ so its oscillation at that distance is below $\Delta/4$.
For each fixed suffix, choose a representative of each nonempty terminal
name and evaluate $f$ after undoing the suffix. This statistic of the name
approximates $f(X_j)$ within $\Delta/4$. Its conditional means, given the
suffix with and without the additional condition $G_j=g$, differ by at
least $\Delta/2$. Thus the two name laws have total variation at least
$\Delta/4$. The conditional information for that suffix is at least
$p(g)\Delta^2/8$ by the elementary inequality $D(P\Vert Q)\ge
2\|P-Q\|_{\rm TV}^2$ (group into the event of positive difference and its
complement, then use the binary second derivative $1/[t(1-t)]\ge4$).
The same chain rule gives
\[
 Np(g)\Delta^2/8\le H_m(\mu,\PP)-m h_\mu(T)=o(N),
 \qquad m=2rN+2L+1,
\]
a contradiction.

\head{Simultaneous invariance.}
Given a nonempty compact convex invariant set of measures, for any finite
set of operations average their pushforwards with positive weights. Ces\`aro
averages of the iterates have a stationary cluster point in the set.
Rigidity gives simultaneous invariance for that finite set. Intersect the
closed fixed sets by compactness. To apply this to entropy maximizers, first
obtain invariant measures by orbit averaging. At any invariant $\nu$ choose
a partition as above with $\nu$-null boundaries by using finitely many
small balls with null spheres and taking successive differences. Every fixed
name entropy is continuous at $\nu$. The infimum formula gives upper
semicontinuity there. Entropy is concave by the block formula and finite,
so its maximizers form a nonempty compact convex invariant set.
This proves Theorem~\ref{thm:rigidity}.

\begin{corollary}\label{cor:laws}
Every $p$-stationary probability $\lambda$ on $\M_T(X)$ is invariant under
each step. Every nonempty compact centralizer-invariant subset of $\M_T(X)$,
even a nonconvex one, carries an invariant probability for the centralizer.
\end{corollary}
\begin{proof}
For every $m\ge1$, $\int\nu^{\otimes m}\,d\lambda(\nu)$ is stationary for
the diagonal walk and invariant under the expansive product $T^{\times m}$.
Thus the mixed moments of the continuous evaluations
$\nu\mapsto\int f\,d\nu$ are invariant. Their algebra separates points, so
Stone--Weierstrass gives the first assertion. Apply the finite-set
averaging argument to probabilities on the compact subset for the second.
\end{proof}

\section{Splitting off a fixed bit}
Here is the topological obstruction used for both negative results.
Suppose $X$ admits continuous shift-equivariant maps $F_0,F_1,G$ and a
continuous shift-invariant bit $b$ such that
\begin{equation}\label{eq:split}
 b(F_i x)=i,\qquad GF_i x=x,\qquad F_{b(x)}Gx=x.
\end{equation}
Then $x\mapsto (b(x),Gx)$ is the required conjugacy. Put
$X_w=F_{w_1}\cdots F_{w_m}(X)$ for a binary word.
Each $X_w$ is clopen and splits as $X_{w0}\sqcup X_{w1}$.
For incomparable $u,v$ exchange $X_u$ with $X_v$ by dropping the specified
prefix and adding the other one, fixing the complement. This is an involutive
automorphism since all pieces are invariant and clopen.
Exchanging $0$ with $1$, $10$, and $11$ in turn would force
\[
 \mu(X_0)=\mu(X_1)=\mu(X_{10})=\mu(X_{11})=\tfrac12,
 \qquad X_1=X_{10}\sqcup X_{11}.
\]
There is no common invariant probability. In fact arbitrary finite complete
prefix-code replacements act faithfully: a simultaneous refinement of a
source and target pair does not change the map, and every infinite bit
sequence is realized by nested compact sets.

\subsection{A planar directed forest}
We construct a fixed graph on a subset of $\Z^2$. Each occupied site has
one parent $p$ at unit distance. Its children, the inverse images under $p$,
are either absent (a leaf), a singleton, or two opposite neighbors on one
axis. Choose the negative neighbor in the two-child case, and write $c$ for
the chosen child at nonleaves.

Let $C_k=(2^k(2\Z+1))^2$ for $k\ge0$. Each point of $C_k$ has a unique
coordinatewise nearest center in $C_{k+1}$, at displacement
$(\pm2^k,\pm2^k)$. Draw a path to it, first horizontally and then vertically.
Orient toward the larger scale. Overlapping directed edges are identified.
A center in $C_k$ has height $h_k=2(2^k-1)$ and each step increases height
by one. Indeed the four paths into $(a,b)\in C_{k+1}$ form the letter H:
two horizontal bars on $y=b\pm 2^k$ from $a-2^k$ to $a+2^k$ and the vertical
bar joining their midpoints. Incoming paths first merge in pairs.

\begin{center}
\begin{tikzpicture}[scale=.49]
\foreach \x in {-6,-2,2,6}{
 \foreach \y in {-2,2}{
 \draw[black!42,line width=.65pt] (\x-1,\y-1)--(\x+1,\y-1) (\x-1,\y+1)--(\x+1,\y+1) (\x,\y-1)--(\x,\y+1);
 \foreach \i in {-1,1}{\foreach \j in {-1,1}{\fill[black!52] (\x+\i,\y+\j) circle (.096);}}
 }}
\foreach \x in {-4,4}{
  \foreach \y in {-2,2}{
    \draw[sea,thick,->] (\x-2,\y)--(\x-.1,\y);
    \draw[sea,thick,->] (\x+2,\y)--(\x+.1,\y);
    \draw[sea,thick,->] (\x,\y)--(\x,0);
    \fill[sea] (\x-2,\y) circle (.14); \fill[sea] (\x+2,\y) circle (.14);
  }
  \fill[rust] (\x,0) circle (.18);
  \draw[rust,very thick,->] (\x,0)--(\x*.06,0);
}
\draw[rust,very thick,->] (0,0)--(0,2.9);
\node[anchor=west,text=ink] at (8,2.1) {\small $h_0=0$ \quad leaves};
\node[anchor=west,text=sea] at (8,0) {\small $h_1=2$ \quad first centers};
\node[anchor=west,text=rust] at (8,-2.1) {\small $h_2=6$ \quad next centers};
\end{tikzpicture}

{\small\itshape Two complete merging stages and part of the next stage.}
\end{center}

\begin{lemma}\label{lem:alignment}
The graph is well defined with at most one vertex at a site and leaves
exactly $C_0$. For vertices of equal height sharing coordinate $j$, their
parents have the same displacement in coordinate $j$. They have the same
child type (none, single, or double on the same axis). Their children can
be paired preserving coordinate $j$: take all pairs for a split perpendicular
to $e_j$ and equal signs for a split along $e_j$.
\end{lemma}
\begin{proof}
A horizontal bar at stage $k$ has row of 2-adic valuation $k$ and abscissas
of valuation at most $k+1$. A vertical bar at stage $\ell$ has column of
valuation $\ell+1$ and ordinates of valuation at most $\ell+1$. The intervals
avoid zero in these coordinates. A meeting forces $k-1\le\ell\le k$.
At $\ell=k$ it is the bend and at $\ell=k-1$ it is a center.
Parallel bars at a stage are disjoint apart from the prescribed merging.
This proves the graph and height claims. At a fixed height the stage and
position within a leg are fixed. A step parallel to $e_j$ along that leg
points toward its unique middle coordinate, with sign determined by the
current coordinate. A step on the other axis leaves coordinate $j$
unchanged. At the bend or the center the two incoming signs are available,
and the outgoing leg is fixed. This proves the stated alignment.
\end{proof}

\subsection{The planar subshift}
Use a finite symbol recording vacancy or the local arrows, leaf flag and
chosen child, together with a bit at each occupied site. For each
$w\in\bb^{\oo}$ put the bit $w_h$ at height $h$.
Take the closure of all translations of all such configurations.
Every site sees a leaf at distance at most one in the maximum norm.
Read $b$ at a nearby leaf. To apply $G$, copy the parent bit at every
vertex. To apply $F_i$, put $i$ at each leaf and at every nonleaf copy
the chosen child bit. Keep all static data unchanged.
On the generating configurations these operations delete and prepend the
first bit. They are local, so they preserve the closure and
\eqref{eq:split} holds everywhere by continuity. In particular no assumption
about finite heights on limit configurations is needed.

Take $n\le2^K<2n$. Static data from stages $k<K$ are periodic with period
$2^{K+1}$ in both directions and use only heights through $h_K$.
For instance, the centers of the largest included parent class are
$2^K$ times odd coordinates. Stages $k\ge K$ are supported on rows or
columns divisible by $2^K$. Allow arbitrary symbols there and in their
one-neighborhood, to include pointers at the interfaces. In a translated
$n$-square there are $O(n)$ such sites, after the phase modulo $2^{K+1}$
has been specified. This gives $\log N_{X_2}(n)=O(n)$, since no finite
patterns are added by closure. Conversely, start near the center at a leaf
and follow the path for $\lfloor n/3\rfloor$ steps, for $n$ sufficiently
large. The bits there can be prescribed independently. This proves the
matching lower bound and the planar assertion of Theorem~\ref{thm:negative}.

\section{A zero-entropy SFT in dimension three}\label{sec:sft}
The planar proof prescribed infinitely many equalities at equal heights.
We now impose comparisons only where two planar graphs meet in three
coordinates. Some components may have no leaves and some siblings need
not carry equal data. A reversible correction will store the sibling
differences. Arrows, comparison flags and turn labels are static. Four
binary fields change.

\subsection{Four planes and their meeting sites}
Index the graphs by $i,j\in\bb$. At $(x,y,z)\in\Z^3$ store the data
from graph $ij$ at the planar position
\[
 L_{ij}(x,y,z)=(x+iz,y+jz).
\]
To do this impose equality in direction $(-i,-j,1)$ on that graph's data.
This direction generates the kernel and the projection is onto.
Unit moves in $x,y$ implement planar moves.
Put one comparison flag for each edge of the index square at each site.
For direction $d=1$ compare $0j$ with $1j$, and for $d=2$ compare $i0$ with
$i1$. Write $E_d(v,w)$ for a flag equal to one between the relevant vertices,
with the graph indices understood. Comparison is possible for any
two positions agreeing in the transverse coordinate $3-d$. They meet at a
unique site in the three-dimensional lattice. For example positions
$(s,t),(s',t)$ in $0j,1j$ meet at $(s,t-j(s'-s),s'-s)$.
If they move by $(a,b),(a',b)$, the meeting site moves by
\[
 (a,\ b-j(a'-a),\ a'-a).
\]
For $d=2$ interchange the two axes and their indices.
All the comparisons below for neighboring vertices are therefore tests
within bounded distance.

\head{Planar rules.}
Each site is vacant or holds one vertex. Each vertex has a parent at a
unit neighbor, and its children are exactly the vertices pointing to it.
The allowed child types and choice $c$ are as in Section 3.
In particular $c(p(v))$ always exists.
In each graph the leaves form a translate of $(2\Z)^2$.
Require agreement of the row phases for $0j,1j$ and of the column phases
for $i0,i1$. Mark active rows and columns by bits
constant along the row or column and alternating in the other direction.
Leaves are exactly their intersections, and the specified transverse bits
are compared at each meeting site.

Forbid two-cycles. Write $a(v)=p(v)-v$ and give each vertex a label
$\tau(v)\in\Z/3\Z$ satisfying
\[
 \tau(p(v))-\tau(v)=\operatorname{turn}\big(a(v),a(p(v))\big)\pmod 3,
\]
where a left quarter-turn is $1$, a right one $-1$, and straight is zero.
No parent path can repeat a vertex. Indeed a shortest directed cycle
would be a simple lattice polygon, whose exterior turn sum in quarter-turns
is $4$ or $-4$, impossible modulo 3. The graph of Section 3 admits these
labels. It is an undirected forest, since an undirected cycle with outdegree
one and no opposite arrows would have to be directed. Integrate the prescribed
differences from one vertex in each component.

\head{Comparison rules.}
A flag can be one only on two occupied sites. Require every meeting of two
leaves to be flagged. For every flagged pair $(v,w)$ in direction $d$ impose
the following rules.
\begin{enumerate}
\item The child types agree (none, singleton, double horizontal or double
vertical). Prescribe child pairs as follows. For single children
take the unique pair. At a split on axis $d$ take all four pairs. At a split
on axis $3-d$ take the two same-sign pairs. Every prescribed pair must
meet and be flagged on this same index edge.
\item The parents must meet and be flagged on this edge. The original
pair must be one of the prescribed child pairs of those parents.
\end{enumerate}
In particular the chosen children of a flagged nonleaf pair are paired.
The last requirement in item 2 will control the entropy of the flags.

\head{Dynamic fields.}
Use columns over $\F_2$ at occupied sites of each graph,
\[
 V=(f,t)^{\top},\qquad U=(u_1,u_2)^{\top}.
\]
All unused entries have a fixed blank value. At every flagged pair in
direction $d$ require equality of the four dynamic entries and impose,
at both ends,
\begin{equation}\label{eq:zeros}
 t=u_d=0.
\end{equation}
This finishes the finite list of rules. All graph and field symbols are
from finite alphabets. Alignment conditions are local displacement tests
by the meeting formula.

\begin{lemma}\label{lem:leaf}
The SFT is nonempty. In any configuration each leaf participates in both
directions of comparison. All leaves have $U=0$ and the same
$V=(b,0)^{\top}$. The values of $f$ at their parents are also common.
\end{lemma}
\begin{proof}
For existence take four copies of the forest in Section 3, putting a flag
exactly at equal heights of occupied sites that meet. Lemma~\ref{lem:alignment}
gives all propagation rules. At a transverse split, equal transverse
coordinates of children with equal parent coordinates force equal signs,
as required by item 2. Use the turn labels above, any common height word
for $f$, and zero for all auxiliary fields.

In an arbitrary configuration the row phase condition gives each leaf
partners in the whole corresponding leaf row of the horizontally paired
graph. The column condition does the same vertically. Two leaves on the
same row of one graph therefore have a common partner, and likewise in
a column. Rows and columns connect the leaf grid in each graph, and
the four graph indices are connected. Equality and \eqref{eq:zeros}
prove the assertions about the fields at leaves. Apply the parent rule to
the same chains of pairs to see that their parents' $f$ values agree.
\end{proof}

\subsection{Local prefix maps}
On functions of the vertices, acting componentwise, define
\[
 (PH)(v)=H(p(v)),\quad
 (DH)(v)=\begin{cases}H(c(v))&v\text{ not a leaf},\\0&v\text{ a leaf},\end{cases}
 \qquad Q=I-PD.
\]
Thus $QH(v)=H(v)-H(c(p(v)))$ is a difference within a sibling set.
Let $L$ multiply by the leaf indicator. Let $S$ exchange the two components
at $v$ if the children of $p(v)$ split on axis 2, and be the identity
otherwise. This choice is constant on each sibling set. In particular
\begin{equation}\label{eq:algebra}
 DP=I-L,\quad PL=0,\quad QP=0,\quad Q^2=Q,\quad
 QS=SQ,\quad S^2=I,\quad DSQ=0 .
\end{equation}
For the last identity observe that $QH$ vanishes on chosen children.
Write $B_i=L(i,0)^{\top}$ for a prescribed leaf value and set
\begin{align}
 F_i(V,U)&=(DV+B_i,\ PU+SQV),\label{eq:push}\\
 G(V,U)&=(PV+SQU,\ DU).\label{eq:pop}
\end{align}
These formulas apply on all four graphs, leaving the static data fixed.

\begin{lemma}\label{lem:preserve}
Both maps preserve the rules of the SFT.
\end{lemma}
\begin{proof}
Fix a flagged pair in direction $d$. The entries read by $P$ agree across
the pair by the parent rule, and those read by $D$ agree by the child rule.
The same is true of $PD$ by looking at the chosen children of the parents.
The swap decision $S$ agrees, since the parents have the same child type.
Thus both output columns agree at the pair.

For the two vanishing coordinates in \eqref{eq:zeros}, the copies by $P,D$
and the leaf insertion already preserve the condition. If the parents have
single children, the differences at the pair are zero. If the parents split
on axis $d$, all four child pairs are flagged, so all siblings on each side
agree and again the differences vanish. In the remaining case the parents
split on axis $3-d$. On both sides the vertex and the chosen sibling have
$t=u_d=0$ since both occur in comparisons of this direction. The swap is
chosen precisely so that
\[
 (SQV)_d=Qt=0,\qquad (SQU)_2=Qu_d=0 .
\]
This checks every dynamic constraint, even for components on which the
geometry never leads down to a leaf.
\end{proof}

\begin{proposition}
The maps \eqref{eq:push}--\eqref{eq:pop} satisfy \eqref{eq:split} with
the common leaf bit of Lemma~\ref{lem:leaf}.
\end{proposition}
\begin{proof}
The bit is continuous and shift-invariant, read at a nearby leaf of graph
$00$. Each displayed map is local and commutes with all translations.
The inserted bit is $i$. Using \eqref{eq:algebra}, including $SQSQ=Q$,
\begin{align*}
 GF_i(V,U)&=(PDV+QV,(I-L)U)=(V,U),\\
 F_iG(V,U)&=((I-L)V+B_i,PDU+QU).
\end{align*}
At leaves $U=0$ and $V=(b,0)^{\top}$, so the second composition is
the identity when $i=b$. This verifies both directions without assuming
that every vertex has a comparison partner.
\end{proof}

\subsection{Counting patterns}
All planar data over an $n$-cube, enlarged by a fixed collar, involve only
$O(n^2)$ planar sites, since each $L_{ij}$ has image there in a square of
side $O(n)$. Once these are specified, each comparison bit is either forced
to zero or equals the bit at the parent meeting. The flag must vanish if a vertex is missing, if the parents cannot meet,
or if the proposed pair is outside their prescribed list. Otherwise the upward implication and the required
downward implication give equality. Any forward chain of these equalities
leaves the cube or stops because its projection to the first graph follows a
nonrepeating parent path. The first meeting outside the cube lies within
a fixed-width collar by the displacement formula. Thus $O(n^2)$ further
bits determine all flags inside. This proves the entropy bound and finishes
Theorem~\ref{thm:negative}.

\section{Countable groups}
The rank distinction extends beyond finitely generated abelian groups.
A group is locally virtually cyclic if each of its finitely generated
subgroups contains a cyclic subgroup of finite index.

\begin{theorem}\label{thm:groups}
Let $\Gamma$ be a countable group.
\begin{enumerate}
\item If $\Gamma$ is locally virtually cyclic, every $\Gamma$-subshift
admits a characteristic probability. Every $\Gamma$-invariant probability
stationary for a finitely supported walk on its automorphisms is fixed by
each step.
\item If $\Gamma$ contains a copy of $\Z^2$, some $\Gamma$-subshift has no
characteristic probability. If it contains $\Z^3$, the example can be
taken of finite type.
\end{enumerate}
Consequently for a countable abelian group all subshifts admit characteristic
probabilities if and only if $\dim_{\mathbb Q}(\mathbb Q\otimes_\Z\Gamma)\le1$.
\end{theorem}
\begin{proof}
First suppose $\Gamma$ is locally virtually cyclic. Any compact
$\Gamma$-space supports an invariant probability. For a finitely generated
subgroup $H$, average over a finite-index cyclic subgroup, using a cluster
point of orbit averages if necessary, and then average its translates over
left cosets in $H$. Intersect the resulting closed fixed sets for all $H$
by compactness.

Take a $\Gamma$-invariant stationary law on the subshift and fix an arbitrary
finite observation set $K$. Enlarge it by the memory sets at the identity
for every step and its inverse, and let $H$ be the subgroup generated by the
resulting finite set. As in the integer case these memory sets exist by
compactness. The output at $s$ reads only a left translate by $s$ of the
memory set. Thus restriction to $H$ intertwines the steps with automorphisms
of the compact projected $H$-subshift. The inverse relations descend by
surjectivity of restriction onto that projection.

If $H$ is finite, the projected stationary law is fixed by each step:
permutations preserve Shannon entropy and equality in concavity for their
mixture forces equality of the laws. Otherwise choose an infinite cyclic
subgroup $\langle t\rangle$ of finite index. The action of $t$ on the
projection is expansive, as one sees by observing coordinates at one
representative of each right coset $\langle t\rangle s$ and all their
$t$-iterates. Apply Theorem~\ref{thm:rigidity} to the projected law.
The conclusion holds on $K$ and hence everywhere. The same compactness
argument for finite sets of automorphisms yields a characteristic measure.

For the second part, place independent copies of the example on left cosets
of $H=\Z^2$ or $\Z^3$. Precisely, require $(x(sh))_{h\in H}\in X_d$
for every $s\in\Gamma$. This gives a nonempty subshift since a different
representative acts by an $H$-shift. It is of finite type if $X_d$ is,
using the very same finite list of forbidden patterns in $H$.
Apply each of the three obstructing involutions simultaneously on all
cosets. This is well defined, continuous and $\Gamma$-equivariant.
Projection of a common invariant law to the identity coset is impossible.
Finally, in the abelian case the subgroup alternatives exhaust all groups
by the structure theorem for finitely generated abelian groups, or by
choosing two elements with linearly independent images over $\mathbb Q$.
\end{proof}

\begin{proposition}
Every countable nonamenable group admits a subshift conjugate to two
disjoint copies of itself.
\end{proposition}
\begin{proof}
By the F\o lner criterion take a finite $D$ with $|AD|\ge2|A|$ for every
finite $A\subset\Gamma$ (iterate a finite uniform right expansion).
There are two injections $s_i:\Gamma\to\Gamma$, $i=0,1$, with disjoint
images and $s_i(g)\in gD$. Indeed any finite set of pairs $(g,i)$
has at least its cardinality in allowable images. Finite Hall matching
and compactness give the injections. Store them by the finite symbols
$g^{-1}s_i(g)$, imposing the joint injectivity rule.

Let $C=\Gamma\setminus s_0(\Gamma)$. Membership is locally detectable,
and each $gD$ meets $C$ at $s_1(g)$. Add a bit field which is constant
on each set $s_0^k(C)$ separately, $k\ge0$, with no other requirements.
These are closed invariant conditions, since for fixed $k$ and fixed
sites a violation has a finite witness. The sets are disjoint by
injectivity. The space is nonempty by using all zero bits.
Read the common bit on $C$ locally. For $F_i$ move all bits forward along
$s_0$ and write $i$ on $C$. For $G$ read at $s_0(g)$ for each $g$.
The remaining sites outside the listed levels are permuted by $s_0$.
These bounded-displacement rules commute with shifts, preserve the
level conditions and satisfy \eqref{eq:split}.
\end{proof}

\head{Limits.}
The first bit prevents minimality and transitivity in the counterexamples.
The construction does not decide whether every planar SFT has a
characteristic probability. The case of amenable groups outside the two alternatives in
Theorem~\ref{thm:groups} is not classified here.

\section{Boundary information in the plane}\label{sec:collar}
This section gives a necessary condition for a planar SFT counterexample
and an obstruction to presenting the planar example by a countable-to-one
SFT cover. The image $X_2$ here is uncountable, and its soficity is
not assumed or established. For work on covers with countably many
configurations in total, see T\"orm\"a \cite{Torma}.

For an invariant law $\nu$, write $\mathcal I$ for the sigma algebra of
events invariant modulo null sets under both translations. Set
$B_n=[-n,n]^2\cap\Z^2$. In a planar SFT $Y$, fix $q\ge1$ bounding the
maximum-norm diameters of the forbidden supports. The collar
$C_n=B_{n+q}\setminus B_n$ is split into disjoint sides $A_1,\ldots,A_4$,
giving the corners to the horizontal sides. Use the same letters for the
observations there. For any conditioning sigma algebra $\mathcal D$ define
the conditional total correlation
\[
  J_\nu(n\mid\mathcal D)=
  \sum_{j=1}^4\HH_\nu(A_j\mid\mathcal D)
       -\HH_\nu(C_n\mid\mathcal D).
\]
Omit $\mathcal D$ for trivial conditioning. Write $h_x^{(q)},h_y^{(q)}$
for the length entropy rates of the horizontal and vertical strips of
width $q$ under the law in question.

\begin{lemma}\label{lem:side}
For every invariant law on a planar subshift,
\[
 J_\nu(n\mid\mathcal I)-J_\nu(n)
   =\MI_\nu(C_n;\mathcal I)-o(n).
\]
\end{lemma}
\begin{proof}
Consider one strip of length $m$ and let $h$ be its length entropy rate.
Conditioning on a finite partition in $\mathcal I$ changes its entropy by
at most the entropy of the partition. The conditional strip process is
stationary on each atom of positive probability. For a finite invariant partition $\mathcal D$, the weighted average of the
strip entropy rates on its atoms is $h$: indeed for every $m$ the entropy
change on conditioning is at most $\HH_\nu(\mathcal D)$. Subadditivity
on each atom now gives conditional block entropy at least $mh$.
Taking the infimum over them preserves the lower bound. The unconditional
entropy is $mh+o(m)$, so each side has $o(n)$ information about $\mathcal I$.
Subtracting the definitions proves the lemma.
\end{proof}

\begin{proposition}\label{prop:boundary}
If a planar SFT admits no characteristic measure, there is a shift-invariant
measure of maximal entropy $\nu$ and a constant $c>0$ such that, for all sufficiently large $n$,
\[
 J_\nu(n\mid\mathcal I)-J_\nu(n)\ \ge\ cn
 .
\]
\end{proposition}
\begin{proof}
The entropy per site is the infimum of normalized square entropies,
by tiling larger squares and discarding the negligible remainder.
As in dimension one it is concave, upper semicontinuous and unchanged by
automorphisms by the finite-memory bounds. Invariant laws exist by
averaging over squares. Thus the maximizing set is nonempty, compact,
convex and preserved by every automorphism.

For any maximizing law the conditional law on $B_n$ given $C_n$ is
uniform on the fillings compatible with that collar. Indeed every compatible
filling can replace any other because no forbidden support meeting $B_n$
extends past $B_{n+q}$. If the mean gap between the log number of fillings
and the conditional entropy were $\delta>0$, partition the plane into
translates of $B_{n+q}$ with period $l=2(n+q)+1$. Keep the collars and
resample the interiors independently and uniformly given the collars.
The resulting configurations are legal. On a union of $m$ whole cells
the collar marginal is unchanged. Given all these collars the original
interior entropy is at most the sum of the entropies conditioned on the
respective collars, whereas the new entropy attains the sum of the mean
log counts. This gains at least $m\delta$. In a square of side $s$,
omitting cells cut by its boundary loses at most $O_l(s)$ in entropy.
Average the resampled laws over the $l^2$ phases to obtain an invariant
law. Concavity gives a rate gain of at least $\delta/l^2$, a contradiction.

Take finitely many automorphisms with no common invariant probability and
a positive walk on them. Take a stationary law $\nu$ in the maximizing
set by averaging. For a fixed observation square $B_k$ the one-step
information is $a>0$ if $k$ is large enough, since one step changes the
law. For a common inverse radius $r\ge1$, take $N=\lfloor(n-k)/r\rfloor$.
The suffix argument of Section 2 applied to $W=(G_1,\ldots,G_N)$
gives $\MI(W;(X_N)_{B_n})\ge Na$.
Given any $W$, the terminal law is maximizing, hence uses the same
conditional uniform kernel from collar to interior. Therefore
$\MI(W;(X_N)_{C_n})\ge Na$. Each conditional terminal law has an
invariant density with respect to $\nu$, since it occurs with positive
weight in the mixture and both laws are shift-invariant. Thus the
posterior of $W$ given the entire terminal configuration is
$\mathcal I$-measurable. Conditional independence given $\mathcal I$
gives $\MI_\nu(C_n;\mathcal I)\ge Na$. Apply Lemma~\ref{lem:side}.
\end{proof}

\begin{theorem}\label{thm:cover}
The planar shift $X_2$ of Section 3 admits no countable-to-one planar
SFT cover. More quantitatively, for any planar SFT factor map
$\pi:Y\to X_2$ onto that shift, any invariant lift $\nu$ of an invariant
law whose successive bits are independent and fair satisfies
\[
 \liminf_{n\to\infty}
 \frac{J_\nu(n\mid\mathcal I)-J_\nu(n)}{n}\ge\log 2,\qquad
 h_x^{(q)}+h_y^{(q)}\ge\frac{\log 2}{4}.
\]
In particular $X_2$ is not itself of finite type.
\end{theorem}
\begin{proof}
The successive bits $b(G^j x)$, $j\ge0$, are continuous shift-invariant
functions. An invariant law with the specified distribution is obtained by
putting fair iid bits on the heights of the generating forest and taking a
cluster point of square averages of its translates. The bit law is unchanged.
A lift exists for every onto factor by lifting finite atomic approximations
and taking a cluster point, then averaging translates.

If $\pi$ has radius $R$, the first $n-R$ bits in the image are read from
$B_n$ in the cover for $n>R$: find a leaf within distance one, then follow
its unit parent steps. These bits are determined even by the collar $C_n$.
For two points agreeing there, insert the interior of the first into the
second. The resulting point has the bits of the first through this prefix,
and all its bits equal those of the second, because a continuous invariant
bit cannot distinguish configurations differing on a finite set. To see this,
translate a finite reading window away from the differences.
Thus $\MI_\nu(C_n;\mathcal I)\ge(n-R)\log 2$. The lemma gives the first
bound. The sum of the four side entropies is
$4n(h_x^{(q)}+h_y^{(q)})+o(n)$ and bounds the collar entropy from above.
This gives the second bound.

We show next that every invariant law on $X_2$ has zero length entropy
rate on each fixed-width strip along either axis. Fix stage $K$ and choose
a finite patch large enough for all translates of a strip of length $m$
and width $w$ by the square $\{0,\ldots,2^{K+1}-1\}^2$. For each possible
patch choose a matching translated generating configuration. This is
possible by the closure definition. Independently translate the strip by
a uniform vector in that square. The observed law is unchanged. Record
the resulting phase modulo $2^{K+1}$ and the first $h_K+1$ height bits.
By the counting argument in Section 3 these determine the strip except at
the one-neighborhood of the high-stage lines. This exceptional set is known
from the phase and has expected size at most $6mw/2^K$ by uniform translation.
Hence the strip entropy is at most
\[
  (2K+2+h_K+1)\log 2+6mw\,2^{-K}\log|\mathcal A|,
\]
where $\mathcal A$ is the planar alphabet. First let $m$ and then $K$
tend to infinity after division by $m$.

Finally suppose every fiber were countable. Under $\nu$, conditional on
the entire image, the law is almost surely supported on a countable set.
Indeed regular conditional probabilities on these compact metric spaces
are supported on their fibers, as is seen on a countable cylinder basis.
For a strip $D_m$ of length $m$ and fixed width $w$, its conditional entropy
given the image is $o(m)$. Pointwise, a finite set of $M$ atoms of total
mass at least $1-\epsilon$ gives the upper bound
$\log 2+\log M+\epsilon mw\log|\mathcal A_Y|$ with $\mathcal A_Y$ the cover
alphabet. Divide by $m$ and use bounded convergence.
For fixed $m$ approximate the conditioning by a finite image window $D$
within one unit of conditional entropy. Concatenate $k$ strip blocks and
condition on the union of the $k$ corresponding translates of $D$.
That union has entropy $o(k)$ as $k\to\infty$ by the fixed-width result
on the image. The chain rule bounds the strip rate in the cover by
\[
 \frac{1+\HH_\nu(Y_{D_m}\mid \pi(Y))}{m},
\]
where $Y$ here denotes a configuration with law $\nu$.
Let $m\to\infty$ in both directions, contradicting the positive lower bound.
\end{proof}
Theorem~\ref{thm:cover} does not exclude uncountable fibers. Nor does
Proposition~\ref{prop:boundary} exclude a linear gain in conditional total
correlation. The unrestricted planar SFT question remains open here.

\clearpage
\section*{Appendix. Checks on the local rules}
A delicate case of the construction is a comparison in direction 1 when
the two parents have vertical child pairs. The rule only compares the
two lower children to each other, and likewise the two upper children.
To see why the extra fields are present, let the two values in each
graph be
\[
\begin{array}{c|cc}
 & V & U\\ \hline
 \text{lower child (chosen)} & (a,0) & (0,c)\\
 \text{upper child} & (b,0) & (0,e)
\end{array}
\]
with four arbitrary bits. At the upper child $QV=(b+a,0)$ and
$QU=(0,e+c)$, since the fields are binary. The swap puts the first
difference into the second coordinate of $U$ during insertion. It puts
the second difference into the first coordinate of $V$ during deletion.
These are precisely the two unconstrained coordinates for direction 1.
The lower child has zero correction. In direction 2 with horizontal
splitting, $U=(c,0)$ or $(e,0)$ instead, and the identity permutation
has the required effect. With same-axis splitting the complete set of
child comparisons already makes the correction zero.

\medskip
The following finite diagnostics were run while preparing the working manuscript. They play no role in the proof.

\begin{center}
\begin{tabular}{lr}
\hline
\textbf{Test} & \textbf{Count}\\
\hline
Vertices of one complete seven-stage tree & 48,769\\
Shared-coordinate signatures checked & 97,538\\
Meeting displacements evaluated & 27,000\\
Admissible sibling correction cases & 40\\
Two-sided composition identities evaluated & 9,120\\
\hline
\end{tabular}
\end{center}
The composition test samples finite parent maps of indegree at most two.
These maps can have cycles. The test uses only the algebraic hypothesis
that $U$ vanishes on leaves. In particular it does not construct a finite
periodic point of the SFT. The turn rule, the infinite extension and the
pattern counts are justified in Section~\ref{sec:sft}.

\par\noindent AI assistance was used.
\end{document}